\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,pdfauthor={Baris Ari},
  pdftitle={The lower density of sums of three binary squares}]{hyperref}

\newtheorem{theorem}{Theorem}
\title{The lower density of sums of three binary squares}
\author{Baris Ari\\\small Independent Researcher \(\cdot\) BarisLabs}
\date{}

\begin{document}
\maketitle

\begin{abstract}
The lower asymptotic density of the positive integers representable as
sums of three binary squares is at most \(5/6\). This proves the strict
upper bound \(9/10\) conjectured by Madhusudan, Nowotka, Rajasekaran and
Shallit. The proof counts missing integers in disjoint intervals by
bounding the residues available to a representation at each scale.
\end{abstract}

\section{The density bound}

A \emph{binary square} is zero or a positive integer whose canonical binary
expansion consists of two copies of the same word. A word of length \(m\)
and value \(x\) gives the square \(x(2^m+1)\), where
\(2^{m-1}\le x<2^m\). Let \(S_3\) be the set of sums of three binary
squares, allowing repetitions. Each positive integer represented in this
way contributes once to the density count.

\begin{theorem}\label{thm:density}
The lower asymptotic density satisfies
\[
  \liminf_{N\to\infty}
  \frac{\#(S_3\cap\{1,\ldots,N\})}{N}
  \le \frac56 < \frac9{10}.
\]
\end{theorem}

This proves Conjecture~13 of Madhusudan, Nowotka, Rajasekaran and
Shallit~\cite{mfcs}, numbered Conjecture~15 in the preprint. Their
Theorem~7 uses the two longest words and a common modulus at a power of
two. We apply that argument across an interval at each scale and sum the
omissions. The exact lower density remains undetermined here.

\begin{proof}
For \(m\ge1\) put \(D=2^m\) and consider the interval
\[
                        I_m=[3D^2/2,\,2D^2).
\]
A square with a word longer than \(m\) bits is at least \(2D^2\), so every
summand in a representation of an integer in \(I_m\) has width at most
\(m\). Such summands are below \(D^2\), and a shorter word gives a square
below \(D^2/4\). With at most one word of length \(m\), the sum is below
\(D^2+2(D^2/4)=3D^2/2\). Hence a representation uses at least two words
of length \(m\).

Both corresponding squares are divisible by \(D+1\). The residue of the
sum comes from the remaining summand if its word is shorter, and is zero
if all three words have length \(m\). Including zero, there are at most
\(1+\sum_{j=1}^{m-1}2^{j-1}=D/2\) such residues. Each occurs at most
\(D/2\) times in \(I_m\), whose length is \(D^2/2<(D/2)(D+1)\).
Thus at most \(D^2/4\) of the \(D^2/2\) integers in \(I_m\) belong to \(S_3\).

The intervals are disjoint, and 1 is also missing. Up to
\(N_M=2\cdot4^M-1\) the number of missing positive integers is therefore
at least
\[
         1+\sum_{m=1}^M 4^{m-1}=\frac{4^M+2}{3}>\frac{N_M}{6}.
\]
Taking the lower limit along these cutoffs gives the claimed bound.
\end{proof}

\section*{Formal verification}

The original \href{https://github.com/barislabs/math-research/releases/tag/v1.1.0}
{BarisLabs Math Research v1.1.0 release} checked the proof in Lean~4.33.1
with Mathlib revision \texttt{0df444a}. The theorem
\texttt{BinarySquares.isSquare\_iff\_digits} connects the arithmetic
definition to canonical digit repetition.

Palomar compared the Challenge and Solution statements for two theorems
in Lean~4.36.0.
\begin{itemize}
  \item \texttt{BinarySquares.three\_lowerDensity\_le} gives the \(5/6\) bound.
  \item \texttt{BinarySquares.mfcs\_conjecture\_13} gives the strict \(9/10\) inequality.
\end{itemize}
The registry checked the exported proof with Lean, con-ron and nanoda.
\href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-22-000154&version=1}
{Palomar entry PALOMAR-2026-12-22-000154, version~1}.
Lean Doctor was used locally to inspect a saved build log.

\section*{Contributions and AI disclosure}

Baris Ari directed the research through BarisLabs and selected this result
for publication. OpenAI Codex agents developed the mathematical argument,
wrote the manuscript and Lean proof, and checked them, including
independent AI agent review. Independent human mathematical review remains
unconfirmed.

\section*{Source and licence}

This preprint adapts the note by Baris Ari \(\cdot\) BarisLabs from
\href{https://github.com/barislabs/math-research/tree/v1.1.0/three-squares}
{BarisLabs Math Research v1.1.0}. It recasts the note as a standalone article
and adds the verification record. The original text and this adaptation
are available under \href{https://creativecommons.org/licenses/by/4.0/}
{CC BY 4.0} where BarisLabs controls the rights.

\end{document}